\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The order of the universal four-involution group},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\file}{\path}
\newcommand{\Ftwo}{\mathbb F_2}
\title{The order of the universal four-involution group}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{3 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $G$ be the universal group generated by four involutions in which $(xy)^4=1$ for every pair of involutions. We prove that $G$ has order $2^{268}$ and nilpotency class ten. For finiteness we work in the quotient by the hypercenter. A certificate puts the fourth term of each marked three-generator subgroup in the hypercenter. In the quotient, the conjugates of one mark under the other three split into four sets; generators in different sets commute. A marked generator exchanges sets and forces fourth powers to be central in each of the four resulting subgroups. Sanov's exponent-four theorem gives finiteness. A $2$-quotient calculation and a separate verification of the law on all square-one pairs give the matching order. This answers Problem 20.50 of the Kourovka Notebook.
\end{abstract}

\section{The group and the argument}
Use $x^g=g^{-1}xg$, $[x,y]=x^{-1}y^{-1}xy$, and left-associated iterated commutators. Write $\gamma_1(L)=L$ and $\gamma_{i+1}(L)=[\gamma_i(L),L]$. Call a group \emph{admissible} if $(xy)^4=1$ whenever $x^2=y^2=1$. Allowing the identity in these tests gives the same law. The universal marked group $G_m$ exists: take the diagonal marked subgroup in the product of the admissible marked quotients of the free product of $m$ cyclic groups of order two. Admissibility is inherited by products and subgroups. Deleting any subset of the marks is a split epimorphism onto the universal group on the remaining marks.

\begin{theorem}\label{thm:main}
The ordinary group $G_4$ is a finite $2$-group of order $2^{268}$. Its lower central factors, in order, have binary dimensions
\[
4,6,8,18,24,44,60,60,32,12.
\]
\end{theorem}

The December 2026 edition of the Kourovka Notebook gives $|G_3|=2^{11}$ and asks for $|G_4|$ \cite[Problem 20.50]{KN}. The broader finite-generation question is Problem 18.58. Its editorial note records that a previous affirmative solution was erroneous; see also the original claim in \cite{Jabara}. Our argument uses the four marks. In particular it does not establish local finiteness for arbitrary ranks.

Let $G=G_4=\langle a,b,c,d\rangle$ and $F=\langle b,c,d\rangle\cong G_3$. The binary parity of $h\in F$ is its image in $F/F'\cong\Ftwo^3$ in the ordered basis $b,c,d$. This abelianization follows from the marking and the admissible elementary abelian quotient. Put $Z_0(G)=1$ and let $Z_{i+1}(G)/Z_i(G)$ be the center of $G/Z_i(G)$. Write
\[
Z_\omega(G)=\bigcup_{i\ge0} Z_i(G),\qquad Q=G/Z_\omega(G).
\]
Then $Z(Q)=1$. Indeed, the four marking commutators of a representative of a central element of $Q$ lie in a single $Z_i(G)$, so the representative belongs to $Z_{i+1}(G)$. We use the same letters for images of marked words in $Q$. Any application of the pair law below is made on square-one lifts in $G$.

The computational input to the finiteness proof is the following statement, proved with its replay certificate in Section~\ref{sec:center}.
\begin{lemma}\label{lem:input}
In $G$, the element $[[a,b],[a,c]]$ belongs to $Z_\omega(G)$. The same holds after applying any automorphism of $G$.
\end{lemma}
The second assertion follows from characteristicity. The statement is an upper-central assertion about $G$ itself. A computation in a finite quotient cannot certify this input.

\section{Which conjugates commute}

For two square-one elements $x,y$ of $G$, the commutator $[x,y]=(xy)^2$ is square-one and commutes with each input. In particular $x$ commutes with $x^y=x[x,y]$. These identities pass to the images of the elements in $Q$.

\begin{lemma}\label{lem:colors}
Suppose $p,v\in F$ are square-one and have distinct nonzero basis-vector parities. In $Q$ the elements $[a,p]$ and $[a,v]$ commute.
\end{lemma}
\begin{proof}
Complete the two parities by the remaining basis parity, represented by its marked generator. The three square-one elements generate $F$: its Frattini quotient is its abelianization, since it is a finite $2$-group with elementary abelian abelianization. Universality thus gives a surjective endomorphism of $F$, which is an automorphism by finiteness. The forward and inverse substitutions extend to inverse automorphisms of $G$ by fixing $a$. Apply Lemma~\ref{lem:input} with $b,c$ sent to $p,v$.
\end{proof}

\begin{lemma}\label{lem:coverage}
If the parity of $h\in F$ has weight one or two, then $a$ commutes with $a^h$ in $Q$.
\end{lemma}
\begin{proof}
Three tests suffice. A square-one $h$ passes by the pair law in $G$. For $h=pv$ with $p,v$ as in Lemma~\ref{lem:colors}, the two involutions $a^p=a[a,p]$ and $a^v=a[a,v]$ commute in $Q$: the two commutators commute there and each commutes with $a$. Conjugating by $v$ gives $[a^{pv},a]=1$.

For the third test take square-one $p,q,v\in F$ with basis parities, with the parity of $p$ different from those of $q$ and $v$. Put $u=[p,q]$. The element $u$ has square one in $G$, and $p^q=pu$ has the parity of $p$. In $Q$ one has
\[
[[a,p],u]=1.
\]
Indeed $[[a,p],[p,q]]$ is the shared-$p$ version of Lemma~\ref{lem:input} on the triple $p,a,q$: first permute the original marks, then use the extension argument of Lemma~\ref{lem:colors} to realize $p,q$. The commutator product identity now gives
\[
 [a,p^q]=[a,u][a,p]^u=[a,u][a,p]\quad\text{in }Q.
\]
Both the left side and $[a,p]$ commute with $[a,v]$ by Lemma~\ref{lem:colors}. Hence so does $[a,u]$. Since $u,v$ have square one upstairs, $a$ commutes with both $[a,u]$ and $[a,v]$. Thus $a^u$ commutes with $a^v$, giving the test for $h=uv$.

Here is the exhaustive enumeration that finishes the proof. Use the exact marked table of $F$ described in Section~\ref{sec:center}. Breadth-first words give parities, with all 256 values in each parity fibre. Test squares by multiplication. There are 64 involutions in each of the three basis parities. Insert into a set the square-one elements of weight one or two, all products $pv$ of the second test, and all products $[p,q]v$ of the third. For each previously unseen $u=[p,q]$ and fixed parity of $p$ one may retain a single witness pair. The numbers of newly covered elements at the three stages are respectively
\[
192,\qquad768,\qquad576.
\]
Their union equals the entire set of $6\cdot256=1536$ elements of weight one or two. The standalone check is \file{parity_blocks.py}. No assertion about commutation is required for parity $000$ or $111$.
\end{proof}

\section{The four commuting subgroups}
Index the conjugates $a^h$ by the original $h\in F$ even if some images coincide in $Q$. Let $L$ be generated by these conjugates. It is normal in $Q$, since the complementary marks permute the generators and $a\in L$. For each coset $i$ of $\langle111\rangle$ in $\Ftwo^3$ let
\[
 B_i=\langle a^h:\text{ the parity of }h\text{ belongs to }i\rangle\le L .
\]
There are four cosets, each giving a finitely generated subgroup of $Q$. If $i\ne j$, representatives $h,k$ from the two cosets have $hk^{-1}$ of parity weight one or two. Conjugating back by $k^{-1}$ and applying Lemma~\ref{lem:coverage} proves $[B_i,B_j]=1$. Hence $L$ is the product of these four commuting subgroups. Conjugation by $b$ carries each $B_i$ to a subgroup with a different index, as the parity of $b$ is outside $\langle111\rangle$.

For any $x\in Q$, choose a lift $g\in G$. The fourth power of $[g,b]=b^g b$ is one by admissibility in $G$. In particular, for $x\in B_i$ we have $[x,b]^4=1$ in $Q$. Since $x$ and $x^b$ belong to commuting subgroups,
\[
 1=(x^{-1}x^b)^4=x^{-4}(x^b)^4,\qquad
 x^4\in B_i\cap B_i^b\le Z(B_i).
\]
The finite generation of $B_i$ is important here. Sanov's theorem \cite{Sanov,Hall} implies that $B_i/Z(B_i)$ is finite, since its exponent divides four. By Cauchy's theorem it is a finite $2$-group. Thus $B_i$ is nilpotent, being central-by-nilpotent.

A finitely generated nilpotent group generated by involutions is a finite $2$-group. Its lower central factors are generated by the corresponding simple commutators in the finite generating set. These factors have exponent dividing two by multilinearity on the abelianization, and the series terminates. Apply this observation to each $B_i$. Their commuting product $L$ is a finite $2$-group, and $Q/L$ is an image of the finite $2$-group $F$. Consequently $Q$ is a finite $2$-group. Its trivial center forces $Q=1$. All four generators of $G$ now lie in a common $Z_n(G)$, so $G=Z_n(G)$ is nilpotent. The same observation gives finiteness of $G$ itself. Section~\ref{sec:finite-image} computes its order.

\section{A rank-three centre element in the hypercentre}
\label{sec:center}

Let \(G\) be the universal admissible group on \(a,b,c,d\), where
admissibility means \((xy)^4=1\) for all \(x,y\) of square one.
Use the conventions \(x^y=y^{-1}xy\) and
\([x,y]=x^{-1}y^{-1}xy\), with longer unparenthesized brackets nested
to the left. Put \(Z_0(G)=1\) and
\(Z_\omega(G)=\bigcup_{j\geq 0}Z_j(G)\).

\begin{lemma}\label{lem:hypercenter}
The word \(U=[a,b,c,a]\) and its bracket \([U,d]\) belong to
\(Z_\omega(G)\).
\end{lemma}

We specify the inputs to the finite certificate before describing its
inferences. In particular, we use the ordinary group \(G\) for the
square-one law and for all local substitutions. The image group
\(G/Z_\omega(G)\) is used to interpret the resulting vanishing statements.

\paragraph{Ordinary local identities.}
Every bracket tree on square-one inputs has square one. Indeed,
\([x,y]=(xy)^2=(yx)^2\) for square-one \(x,y\), and this element
commutes with both inputs. This gives bracket symmetry, repeated-input
vanishing and the centralizer rules. The exact rank-three group has
class four. On its three marks \(x,y,z\) the following identity holds:
\[
 [[x,y],[x,z]]=[y,x,z,x].
\]
It is checked in the exact rank-three coordinates by
\file{tree_models.py}, and any substitution of ordinary square-one
inputs into the identity is valid by universality. Rebracketing by this
identity, including its reverse direction, preserves the value of an
ordinary tree.

The ordinary class checks apply to a set of local square-one inputs,
which may themselves be trees. If the inputs split into mutually
commuting parts, a tree involving both parts vanishes. If all but one
generate an elementary abelian group \(E\) of rank at most \(r\), their
group has class at most \(r+1\). To see this, let \(x\) be the remaining
input. All \(x^e\), \(e\in E\), commute pairwise by the involution
law. Their span is an elementary abelian normal subgroup and is an
image of the regular binary \(E\)-module. The augmentation ideal of
that module has zero \((r+1)\)-st power, yielding the class bound. In
particular, three inputs with a commuting pair give class at most
three. If \([x,z]=1\) in the ordinary group, Hall--Witt in
\(\langle x,y,z\rangle\) then gives the exact rotation
\([[x,y],z]=[[z,y],x]\): the two possibly nonzero cyclic triple
commutators are central involutions.

For four inputs with two known commuting pairs, the ordinary bound is
class five. For disjoint pairs, a completed coset enumeration
supplies the ordinary finite upper bound. The input is
\file{matching_quotient.g} and the explanation is in
\file{matching-finiteness.md}.

Adjacent pairs give an ordinary finite group by a central
conjugate-pair argument. The conjugates of the fourth mark are
indexed by \(C_2\times D_8\);
the paired conjugates at indices differing by the central rotation
square have central product in their normal closure. In its central
quotient, two finite disjoint-pair groups generate commuting
subgroups. Schur's theorem and the finite involutory generating set
then give ordinary finiteness.
The two class-five bounds use finite covers with ordinary valid relations.
The adjacent argument and the two scripts are in the files
\begin{verbatim}
matching-adjacent.md
matching_admissibility.g
matching_adjacent_admissibility.g
\end{verbatim}

The remaining graph check is class three whenever the graph of
possibly noncommuting pairs is a path, or a cycle of length at least
five. For four vertices on a path, use the presentation in
\file{commuting_path.g}. Its additional pair-commutator relations
hold because each consecutive triple has commuting endpoints, hence
class at most three. The fourth-power relation on the ordered product
\(x_1x_3x_2x_4\) holds since \(x_1x_3\) and \(x_2x_4\) have
square one. The completed coset table over the trivial subgroup
gives order \(512\), and its regular permutation group has class
three. For a longer path, or a cycle of length at least five, the
support of each simple weight-four marking commutator either splits
into commuting parts or lies on a path of at most four vertices.
Thus all simple weight-four commutators vanish, giving the bound.
These checks are used only on proved ordinary commutation data.

\paragraph{The class-two triple inputs.}
Suppose square-one \(Y,A,C,D\) satisfy
\[
 [Y,C]=[[Y,A],C]=[[A,C],Y]=1.
\]
Their triple on \(Y,A,C\) has class at most two because
both possibly nonzero pair commutators are central in the triple.
The subgroup \(E=\langle Y,C,[Y,A],[C,A]\rangle\) is finite
elementary abelian and is normalized by \(A\). The \(E\)-conjugates
of \(D\) generate a finite elementary abelian subgroup \(B\).
Applying the same argument to \(B\) and \(A\) shows that
\(\langle B,A\rangle\) is finite. This contains the conjugates of
\(D\) by \(\langle Y,A,C\rangle=E\langle A\rangle\), so the
four-input group is finite in the ordinary sense. Its order is a
power of two by the finite-image result.

The finite calculation in \file{class_two_triple.g} starts
from the genuine-relator upper cover in
\file{one_edge_h_witnesses.g} and then imposes the two triple
commutations. The resulting order-\(2^{43}\) group maps onto
the ordinary local group just proved finite. For each square-one pair
in the cover its images are square-one in the ordinary local group.
It is therefore valid to kill the normal closure of the fourth
powers of their products in the cover. The first affine check finds
15 distinct nonidentity defects and gives an order-\(2^{33}\),
class-six quotient. The next check verifies the pair law throughout
that quotient. In particular its ordinary upper identities include
\begin{equation}\label{eq:center-class-two}
 [Y,D,A,D,C,A]=[Y,D,A,C,D,A]=1,\qquad
 [Y,D,A,C,A]=[Y,A,D,C,A].
\end{equation}
The group construction and affine check use GAP and ANUPQ~\cite{GAP,ANUPQ}. Their scripts and word evaluations are
specified in \file{class-two-triple.md}. This uses a finite upper
model for an independently finite local group. It does not infer
ordinary identities from the maximal finite image of \(G\).

Apply \eqref{eq:center-class-two} to \(Y=[a,b,c]\), \(A=a\), \(C=c\), \(D=d\).
Indeed \(X=[a,b]\) commutes with \(a\), so
\(\langle X,a,c\rangle\) has class at most three. Its elements
\(Y=[X,c]\) and \([a,c]\) commute since both belong to its second
lower-central term. Also \(Y\) commutes with \(c\) and
\([Y,a]\) is central there. Writing digit strings in the order
\(0=a,1=b,2=c,3=d\), we obtain the ordinary identities
\begin{equation}\label{eq:center-B2}
 01230320=1,\qquad 0123020=0120320 .
\end{equation}
Write \(B_2=0120320\). Its upper-central status can be checked
separately, before taking any hypercentral seeds. For this check
the ordinary tree normalizer additionally uses the class-six
bound from the class-two triple calculation just described. A
local set on four inputs passes the guard if three of its inputs
have a commuting pair and the bracket of one pair commutator
with the remaining input is trivial. The three-input group has
class at most three by the commuting-pair bound; the exact
cyclic rotation then gives the other triple commutation, so the
triple has class at most two. Ordinary substitutions into the
class-six calculation are thus valid. This guard checks its
premise on the smaller triple, without using a vanishing
conclusion at the surrounding four-input node.

The verifier tests all \(4^4=256\) four-step marking tails of
\(B_2\) using these ordinary rules and obtains the identity in
each case. Repeated application of the definition of the upper
central series gives \(B_2\in Z_4(G)\). This auxiliary check uses
no identities inferred in \(G/Z_\omega(G)\). Thus
\eqref{eq:center-B2} supplies two legitimate hypercentral seeds
and the calculation has no dependence on its output.

\paragraph{The certificate.}
For an ordinary tree value \(t\), write \(t\approx 0\) for
\(t\in Z_\omega(G)\). The rules are as follows.
\begin{enumerate}
\item Ordinary identities give seeds, as do \eqref{eq:center-B2} and their marking
permutations. Normalization uses the ordinary identities and class
bounds already specified.
\item A marking permutation preserves \(\approx 0\), as does
ordinary equality. A bracket is covered if a child is covered.
\item Hall--Witt covers the remaining cyclic triple bracket whenever
the other two are covered. For the three square-one inputs, the
inverses of the inputs may be removed from Hall--Witt. Conjugation
of its factors does not affect vanishing in the quotient.
\item In an exact rank-three local assignment, cover a tree if its
local value belongs to the normal closure of the local pair
commutators already covered. Formally the homomorphism from the
exact rank-three group to \(G/Z_\omega(G)\) factors through this
normal closure. The finite enumeration adds only these commutator
relators, not consequences of an involution newly created in the
quotient.
\item Cover \(t\) if all four \([t,a],[t,b],[t,c],[t,d]\) are
covered. Each of the four then lies in one common \(Z_j(G)\), so
\(t\in Z_{j+1}(G)\). Equivalently the quotient is centreless.
\end{enumerate}

The repository~\cite{repo} contains the certificate builder \file{hypercenter_probe.py}.
The builder uses trees with
at most eleven marked leaves and two root-rotation steps. It
constructs the local implications using at most four leaves on
three rank-three inputs. The targeted run has 2,653 roots,
21,585 rotation nodes, 405 zero nodes from the class-two templates,
856 corresponding equality links, and 204,381 static rank-three
implications. These numbers describe the constructed rule graph,
while the final inference uses only its backward slice. Starting
from the ordinary seeds, with no conditional candidate equations
and no finite-image charts, the rule graph covers both \(0130\) and
\(01203\). The first is a marking permutation of \(U\), the second
is \([U,d]\). Also \(U\) commutes with \(a,b,c\) by the class-four
bound in their rank-three subgroup, so either conclusion suffices.

The export command below records a topologically ordered list of
rows consisting of a node number, its parenthesized bracket tree,
a rule-source tag, and the list of earlier required node numbers.
A seed has no required nodes. Replay rebuilds the ordinary rule
graph, verifies each expression and rule tag, checks that every
required node precedes its use, and checks the two target nodes.
It does not search for an implication proof on replay. The
151-row slice has 63 centre rows, 52 Hall--Witt rows, four exact
rank-three rows, four class-two equality rows, six child rows,
and three marking-permutation rows. Its remaining 19 rows are
the identity, eight ordinary class-two zero instances, and ten
marking images of the hypercentral equality in the second part of
\eqref{eq:center-B2}. The SHA-256 digest
of the exported file is
\begin{quote}
\texttt{36d962520ad39a29d0b7d24c80763ac7}\allowbreak\texttt{5f5c6971fb01d2541801cbab4c9c0d58}.
\end{quote}

\begin{verbatim}
python3 hypercenter_probe.py upper_central_word_lifts_bases.g \
  --weight 11 --depth 2 --rank-three --rotated-centers \
  --class-two-template --rank-three-center-lift \
  --export-center-certificate center-proof.json
python3 hypercenter_probe.py upper_central_word_lifts_bases.g \
  --weight 11 --depth 2 --rank-three --rotated-centers \
  --class-two-template --rank-three-center-lift \
  --replay-center-certificate center-proof.json
\end{verbatim}

For an independent check of the proof rows, run
\begin{verbatim}
python3 verify_center_certificate.py center-proof.json
\end{verbatim}
This checker does not import the implication search. It parses the
trees afresh and reconstructs each local rule witness from its listed
premises, using the ordinary tree normalizer and the exact rank-three
model, and repeats the ordinary fourth-tail check for \(B_2\).

\section{Computing the order}
\label{sec:finite-image}

Let \(G\) be the universal marked group in the theorem. The finite
calculation requires two directions. A finite presentation of relations
valid in \(G\) bounds the size from above. For the other direction we
check that the resulting finite group satisfies the law on \emph{all}
square-one pairs, so that it is itself a marked quotient of \(G\).
The calculations use GAP 4.15.1 and ANUPQ 3.3.2
\cite{GAP,ANUPQ,NewmanOBrien96}. We describe the reductions and give the script
names in the accompanying repository \cite{repo}.

\subsection{A quotient bounding the order from above}

Write \(P_1(H)=H\) and \(P_{i+1}(H)=P_i(H)^2[P_i(H),H]\) for the
lower exponent-two central series. For the universal group
\[
  \gamma_i(G)^2\leq \gamma_{2i}(G),\qquad P_i(G)=\gamma_i(G).
\]
Indeed each \(\gamma_i(G)\) is generated by square-one elements.
Inductively, if \(S\) is such a generating set, the normal closure
of \([s,a]\), for \(s\in S\) and \(a\) a mark, is
\([\gamma_i(G),G]\). Modulo that normal closure the image of
\(\gamma_i(G)\) is central. Each such commutator has square one
because \([s,a]=(sa)^2\), and its conjugates also have square one.
The quotient \(\gamma_i(G)/\gamma_{2i}(G)\) is abelian, which proves
the square containment. This also proves the series equality by induction.

The script \file{pquot_upper.g} constructs a group \(F\) on four
marks with \(31{,}728\) relators. It starts with the mark squares and
fourth powers of pairs of marks and their bounded conjugates. It
also uses the six simple pair commutators, their bounded conjugates,
and commutators of a simple pair commutator with a conjugate of a
mark. In two further witness rounds it closes the marks under
conjugation by a mark and under taking commutators of selected
pairs, retaining \(253\) distinct nonempty witness words. The
weight bounds and free cancellation in the script determine which
words to retain and which pairs to test. The relations contributed
by these rounds are witness squares and fourth powers of products
of two witnesses. All hold in \(G\) by the reasoning above.
One additional family uses the word
\[
  w(x_1,x_2,x_3)=x_1x_2x_1x_2x_3x_1x_2x_1x_3x_2x_3.
\]
Its square is trivial in the universal rank-three group.
This check is available from the exact rank-three certificate
(\file{rank-three-certificate.md}, \file{lean/RankThreeUpper.lean})
and is also used by \file{class8_lifted_upper.py}.
Thus its square is trivial on every square-one triple in \(G\), so
the relators using \(w\) also hold in \(G\).
Consequently \(F\) maps onto \(G\).

At requested exponent-two class bound \(13\), ANUPQ returns
\(V=F/P_{14}(F)\). The base-two logarithms of the cumulative
orders, starting in class one, are
\[
  4,10,18,36,60,104,164,224,268,280.
\]
The run reports completion at class ten, below the requested
bound. In particular \(G/\gamma_{14}(G)\), a marked quotient of
\(V\), has class at most ten. Hence \(\gamma_{11}(G)=\gamma_{14}(G)\)
and the series stabilizes at \(\gamma_{11}(G)\).
For the finite \(2\)-group \(G\) supplied by the ordinary
finiteness proof, this term is trivial.

The script \file{pquot_refined_upper.g} next quotients \(V\) by the
normal closure of the fourth power of \(w(a,b,c^d)d\) and its \(24\)
marking permutations. These relators hold in \(G\), since \(c^d\)
and \(w(a,b,c^d)\) have square one. The \(24\) substitutions give
\(12\) distinct nonidentity values and their normal closure has
order \(2^{12}\). Call the resulting marked group \(U\).
The computation gives \(|U|=2^{268}\), and the successive
ordinary lower-central factors of \(U\) are elementary abelian
of dimensions
\[
   4,6,8,18,24,44,60,60,32,12.
\]
The order ratios come from \file{pquot_refined_upper.g}.
The square containments on the polycyclic generators, checked in
\file{class9_equal_parity.g}, extend to their generated
subgroups because \([\gamma_i(U),\gamma_i(U)]\leq\gamma_{2i}(U)\).
They give the elementary abelian factors.
At this stage \(U\) maps onto \(G/\gamma_{11}(G)\).

\subsection{Reduction of the all-pairs check}

Put \(U_i=\gamma_i(U)\) and set \(U_i=1\) for \(i>10\).
We use \([U_i,U_j]\leq U_{i+j}\) and the computed
\(U_i^2\leq U_{2i}\). In particular \(U_6\) is elementary
abelian. For square-one \(x,y\) the required equation is
\([x,y]^2=1\). When a square calculation involves two factors
\(g\) and \(v\), the exact identity
\((gv)^2=g^2v^gv\) lets us track a change of input via its weight.
An affine calculation below checks an origin and a basis of
directions after the indicated square constraints. Necessary square
constraints may retain prefixes without square-one lifts. Vanishing
on the larger set suffices.

The image of a square-one element in \(U/U_2\) is zero or a
single mark. Indeed, in class two the square of a parity vector
\((e_1,e_2,e_3,e_4)\) has coordinates \(e_i e_j\) in the six
independent pair commutators. The automorphisms needed for the
nonzero parities are checked by \file{substitution_probe.g}.
It checks \(31{,}752\) defining relations for each of five
single-mark replacements and two permutations generating \(S_4\).
The replacement words are
\(212,313,1231321,12123231323,12312312323\)
on the first three marks, replacing only the first mark.
The resulting tuples generate by the finite \(2\)-group basis
theorem, since the corresponding parity vectors form a basis.
The equations therefore give automorphisms. In detail, evaluation
first defines a map out of \(F\), which factors through \(V\) by
the exponent-two class bound and then through \(U\) by the extra
\(24\) relations.

Here is the normalization of a square-one element of parity \(a\).
Modulo \(U_3\), its offset from \(a\) is a combination of the
three commutators of \(a\) with the other marks. To see this,
the square condition through weight three requires its quadratic
offset to commute with \(a\) modulo \(U_4\). For two other marks
\(b,c\), erase the fourth mark and send \(a,b,c\) to the three
units \(1+X,1+Y,1+Z\) in the binary free associative algebra
truncated above degree three and with \(X^2=Y^2=Z^2=0\).
The generated group has exponent dividing four and so is an
admissible finite quotient of \(G\), factoring through \(U\).
There the commutators involving \(a\) commute with \(a\),
while \([[b,c],a]\) has degree-three component
\((YZ+ZY)X+X(YZ+ZY)\ne0\). This forces the \([b,c]\)
coordinate to vanish, for each choice of complementary pair.
Partial conjugations of \(a\) by the other marks remove the
remaining three coordinates, giving a word \(au\) with \(u\in U_3\).

The square of \(au\) through weight five gives a linear
constraint on \(u\) in \(U_3/U_5\). Here \(u^2\in U_6\), and
the square constraint is unchanged by a tail in \(U_5\).
The square map has a \(14\)-dimensional kernel in \(26\)
coordinates, checked by \file{class9_equal_parity.g}.
The script \file{mark_prefix_orbit.g} composes the checked
single-mark replacements with partial conjugations on either
side to find \(14\) independent normalized translations.
A replacement \(a\mapsto at\) with \(t\in U_3\) acts trivially
on \(U_3/U_5\) by weight and therefore translates the normalized
prefix by \(t\). These translations exhaust the square kernel.
The class-four calculation used for their rank is the class-four
quotient of \(U\), since the marked projection onto it has equal
order \(2^{36}\). It follows that a square-one element of parity
\(a\) can be sent to \(aU_5\) by an automorphism fixing the other
marks. For distinct nonzero parities we normalize first one input
and then the other. The second automorphism fixes the first mark
and preserves its coset modulo \(U_5\).

\paragraph{Distinct nonzero parities.}
The script \file{fibre5_basis.g} checks the two-sided fibres
over the marks. In detail put \(M=U_5\), \(W=U_6\), \(T=U_{10}\).
Then \(W\) centralizes \(M\), and \([M,M]\leq T\) is central of
exponent two. For a square-one base \(x\), first solve the
equation \((xp)^2=1\) modulo \(T\) in the elementary abelian
group \(M/T\) and project its solution space to \(M/W\). For
each basis offset choose a lift \(p_i\) with \(xp_i\) square-one.
For each pair \(i<j\) solve \((xp_ip_jw_{ij})^2=1\) for
\(w_{ij}\in W\). These exact lifts exist in the computation.
Indeed this second solve is linear on \(W\) by conjugation.
For a product of selected \(p_i\), the square defect is the
product of the central \([p_i,p_j]\) over the corresponding
pairs, since \(p_i^x=p_i^{-1}\). Multiplying by the corresponding
\(w_{ij}\) corrects the defect. All lifts of the same offset
then differ by an element of \(C_W(x)\). Consequently the
single lifts, corrected pair lifts and a basis of \(C_W(x)\)
generate a subgroup containing all viable offsets.

For \(r\in U\), the function
\[
     n_r(p)=r^{-4}(rp)^4=p^{r^3}p^{r^2}p^rp\qquad (p\in M)
\]
is a homomorphism on \(M\). Each conjugate of \(p\) agrees with
\(p\) modulo \(W\), so rearranging the product for \(n_r(pq)\)
to separate translates of \(p\) and of \(q\) contributes six
copies of \([p,q]\), with product one. For two lifted inputs
the product is \((xp)(yq)=(xy)p^yq\).
The one-sided tests on each chosen direction show
\(n_{xy}(p^y)=1\) and \(n_{xy}(q)=1\).
For the second assertion one may test \((yqx)^4\) and cyclically
rotate the product. Thus both sides may be varied simultaneously.
The run uses twelve bases, including the four marks, with
\(259=1+13+78+167\) directions per base and \(37{,}296\)
one-sided evaluations. All pass.

\paragraph{Equal nonzero parities.}
Normalize the first input, and take the eight possible relative
quadratic offsets and \(2^{14}\) translations for the second input.
The product lies in \(U_2\). Changing it by a tail in \(U_5\)
changes its square by an element of \(U_7\), which has square
one and commutes with \(U_4\). Hence either input may be replaced
by its prefix when checking the fourth power.
The class-ten run of \file{class9_equal_parity.g} checks
all \(131{,}072\) products, with no nonidentity fourth powers.

\paragraph{Both parities zero.}
If both inputs lie in \(U_3\), their commutator lies in \(U_6\).
For one cubic and one quadratic input, only their leading
coordinates affect the commutator square. The discarded correction
lies in \(U_6\) and commutes with the leading weight-five
commutator. For two quadratic inputs, keep both through degree
four, since a tail in \(U_5\) contributes in \(U_7\) and
commutes with the leading commutator in \(U_4\).
The script \file{class10_derived_probe.g} enumerates
\(64\) quadratic heads and retains the six nonzero types
that can pass the square-through-four and square-through-five
tests. At each surviving cubic prefix, the square-through-six
test in the quartic coordinates is affine. It gives \(96\)
families with eight directions each.
For two such prefixes the quartic corrections contribute to the
commutator modulo \(U_7\) by their separate brackets with the
opposite quadratic heads. These contributions lie in \(U_6\)
and their effect on the square is the central bracket with the
original weight-four commutator. The dependence is jointly affine,
so one origin and the separate directions suffice for each pair
of families. The \(79{,}152\) quadratic/quadratic and \(78\)
cubic/quadratic evaluations all give the identity.

\paragraph{One parity zero.}
Normalize the nonzero input to \(mz\) for a mark \(m\) and
\(z\in U_5\), and write \(x\) for the zero-parity input.
If \(x\in U_3\), using \(m\) in place of \(mz\) changes the
commutator only in \(U_8\) and does not change its square.
If \(x\in U_5\), the commutator already lies in \(U_6\).
For weight three, \file{class10_mixed_probe.g} enumerates
the cubic coordinates and the quartic solutions to the
square-through-seven equations. It obtains \(768\) prefixes.
At each it solves the square-through-eight affine equations in
the weight-five coordinates, with ten homogeneous directions.
Those directions change the commutator in \(U_6\), and its
square changes by their bracket with the weight-four term.
Weight-six input tails do not affect the square. The resulting
\(33{,}792\) basis and origin evaluations all vanish.
For weight four only the leading coordinate matters. The
weight-eight square and the four weight-ten commutator squares
are binary quadratic functions of the \(18\) leading coordinates.
GAP exports the single and double support values, and
\file{class10_mixed_weight4.py} checks all \(2^{18}\)
inputs. All four commutator squares vanish on the \(4{,}147\)
vectors with trivial weight-eight square.

For weight two, the six possible nonzero heads are the basic
pair commutators, as checked by the derived-pair verifier and
\file{class10_mixed_quadratic.g}. Up to a mark permutation take
\([a,b]\). The latter script enumerates \(16\) cubic prefixes and their
\(256\) allowable quartic choices each. It solves the input
square equation modulo \(U_9\) on \(U_5/U_7\). This is affine,
with coefficient rows constant at fixed cubic prefix because
\([U_5,U_4]\leq U_9\) and \(U_5^2\leq U_{10}\).
Let \(h=[x,m]\). A correction to \(x\) in \(U_5\) changes
\(h\) by an irrelevant \(U_8\) conjugation term and by an
element \(v\in U_6\) whose contribution to \(h^2\) is
\(v^hv\). This is linear in the high correction since \(U_6\)
is abelian. The action of \(h\) on \(U_6\) is constant
across the quartic offsets at fixed cubic prefix, since the
change in \(h\) there lies in \(U_5\). A tail in \(U_7\) has
no effect. The \(18{,}944\) evaluations give \([x,m]^2=1\).

Finally replacing \(m\) by \(mz\) adds to this square just the
central bracket
\[
       [[x,m],[x,z]]\in U_{10}.
\]
Indeed \([x,mz]=[x,z][x,m]^z\), with \([x,z]\in U_7\)
of square one and the conjugation correction in \(U_8\).
The displayed bracket depends only on the quadratic head of
\(x\) and the degree-five head of \(z\). The necessary
condition \(z^mz=1\) modulo \(U_{10}\) is a linear equation in
\(U_5/U_{10}\). The projection of its kernel to \(U_5/U_6\)
has dimension \(13\) for each mark. The linear bracket vanishes
on the \(52\) basis directions checked in
\file{class10_marked_tail.g}.

This proves admissibility in every pair family. By universality
the marks give a map \(G\twoheadrightarrow U\), and it kills
\(\gamma_{11}(G)\) since \(U\) has class ten. The two marked
surjections identify \(G/\gamma_{11}(G)\) with \(U\).
The ordinary finiteness argument makes \(\gamma_{11}(G)=1\),
so \(|G|=2^{268}\).

\subsection{Reproduction}
Run \texttt{python3 verify\_finite\_image.py} from the entry
directory. The runner accepts \texttt{--gap} and
\texttt{--gap-root} for an isolated installation. It runs the
cover construction, the marking-map checks, both nonzero-parity
checks and the derived and mixed checks described above, including
the Python enumeration of the weight-four table exported by GAP.
The order computation uses the correctness of ANUPQ and the GAP
polycyclic arithmetic. The Lean certificates for the stated
ordinary identities and the rank-three table are distinct from
this finite-order computation.

\section{Verification materials and scope}
The repository \cite{repo} contains the local group presentations, source code and replay instructions. The rank-three marked group and its universal mapping calculation have a Lean~4.19 kernel check. The rank-four identity $[s,a^b]=B_1B_4$ in the supplementary development is also verified for every admissible marking. Lean also checks the finite rank-three parity coverage and general conjugation identities used by the block argument. The Python proof checks and GAP/ANUPQ computation in Sections~\ref{sec:center} and~\ref{sec:finite-image} are part of the computer-assisted proof. The supplied Lean files do not constitute an end-to-end kernel verification of Theorem~\ref{thm:main}. The source repository records precisely which additional finite checks are formalized.

\end{document}